\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}

\newcommand{\pos}[1]{\left(#1\right)_+}
\title{Conditional criteria for exponents two and three in Cayley diameters}
\author{Niqi Ao\\ University of Melbourne}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For independent random permutations \(X,Y\), we give a lower bound on
\(H(YX^{-1})-H(Y)\) in terms of a family of conditional doubly
stochastic matrices associated with \(X\). A power of these matrices
is used only for comparison: the actual group product contains one
short factor, so the word radius increases additively. Combining this with an alternating-subgroup extraction and a covering argument, we obtain conditional exponents explicitly in terms of entropy deficiency and mixing cost. We separately establish an
unconditional one-point mixing construction with quadratic word
length for fixed accuracy. Finally we quantify a limitation of a
weighted adjacent-three-cycle approach to subset-orbit growth.
Independent short-support routes are stated only as unverified candidate implications. These statements do not establish a new unconditional diameter
exponent for \(A_n\) or \(S_n\).
\end{abstract}
\section{Main statements}
Let \(G\in\{A_n,S_n\}\), let \(S=S^{-1}\) generate \(G\), and
let \(B_R\) be the word ball of radius \(R\). All asymptotic
bounds are uniform in the generating sets under consideration.
For a law \(X\) on \(B_r\), put \(m=\lfloor n/\log n\rfloor\).
For a uniformly random \(m\)-set \(T\), let \(P_T\) be the
conditional one-point matrix after revealing \(X|_{T^c}\),
and put
\[
 K_T=\E(P_TP_T^{\mathsf T}),\qquad
 b_t(X)=\log m-\E_T h(K_T^t),
\]
where \(h\) is mean row entropy.
The main proved conditional estimate (Theorem~\ref{thm:tradeoff}) is
\[
 \boxed{\begin{gathered}
 r\le n^{2+\rho+o(1)},\quad t\le n^{\tau+o(1)},\quad
 b_t(X)\le(\beta+o(1))\log n,\quad 0\le\beta<\tfrac12\\[-1mm]
 \Longrightarrow\
 \operatorname{diam}(G,S)\le
 n^{\,2+\max\{\rho+\tau+4\beta,5\beta\}+o(1)}.
 \end{gathered}}
\]
In particular:
\begin{align*}
 r=n^{2+o(1)},\;t=n^{o(1)},\;b_t(X)=o(\log n)
 &\ \Longrightarrow\ \operatorname{diam}(G,S)\le n^{2+o(1)},\\
 r=n^{2+o(1)},\;t=n^{o(1)},\;b_t(X)\le(\tfrac15+o(1))\log n
 &\ \Longrightarrow\ \operatorname{diam}(G,S)\le n^{3+o(1)},\\
 R=n^{2+o(1)},\;\log|B_R|\ge(1-o(1))n\log n
 &\ \Longrightarrow\ \operatorname{diam}(G,S)\le n^{2+o(1)}.
\end{align*}
The first criterion, allowing radius \(n^{2+o(1)}\), is also
necessary for the corresponding uniform diameter bound: take
the uniform law on \(G\) once the ball is the full group.
For the spectral form, write \(N_T(\lambda)\) for the number of
eigenvalues of \(I-K_T\) below \(\lambda\), counted with multiplicity.
Corollary~\ref{cor:spectral} gives
\[
 \boxed{r=n^{2+o(1)},\quad \lambda=n^{-o(1)},\quad
 \E_T N_T(\lambda)=n^{o(1)}
 \;\Longrightarrow\;\operatorname{diam}(G,S)\le n^{2+o(1)}.}
\]

\paragraph{Independent support-based candidates (not established here).}
Two other research drafts of 30 December 2026 propose the following
implications. We record them solely as candidate routes; the
proofs have not been independently audited or formally verified
and they are not used in the present paper.
For \(R=n^{1+o(1)}\), the proposed criterion
\[
 \begin{gathered}
 \max_{x\ne y}|\{gx:g\in B_R,\ gy=y\}|\ge n^{1-o(1)},\\
 1\ne f\in B_R,\quad |\operatorname{supp}f|\le n^{1/2+o(1)}
 \quad\overset{?}{\Longrightarrow}\quad \operatorname{diam}(G,S)\le n^{2+o(1)}
 \end{gathered}
\]
comes from the synthesis draft. The separate short-word draft proposes,
for fixed \(\varepsilon>0\),
\[
 1\ne f\in B_L,\quad
 |\operatorname{supp}f|\le(3/7-\varepsilon)n
 \ \overset{?}{\Longrightarrow}\
 \operatorname{diam}(G,S)\le n^{1+o(1)}\max(n^2,L).
\]
Thus \(L\le n^{2+o(1)}\) would conditionally yield exponent \(3\).
For the first proposed implication the short stabilizer orbit is
essential to its stated hypotheses.

\paragraph{What is missing.}
The entropy route now requires a uniformly short law whose
conditional-matrix normalized deficiency \(b_t(X)/\log n\) tends
to zero at subpolynomial comparison time \(t\), or a sufficient spectral estimate as above. The trivial bound is
\(b_t(X)\le\log m\). The unconditional one-point result
(Theorem~\ref{thm:onepoint}) does not by itself imply even a constant
improvement of the conditional deficiency.
Finding such a law for arbitrary generators remains an open step.
No unconditional exponent \(2\) or \(3\) is asserted.

The polynomial diameter theorem of Bučić, He and Kučerák
\cite{BHK} follows the earlier quasipolynomial bound of
Helfgott and Seress \cite{HS}. Related quantitative trace and tuple
arguments are developed in \cite{Ao,Eberhard}. All proofs of the
entropy and volume criteria stated above follow in the appendices;
no support-based candidate is promoted to a theorem.

\appendix
All logarithms are natural, \(H\) denotes Shannon entropy, and
products act from right to left.

\section{Conditional matrices and entropy}
For a random permutation \(X\) and \(A\subseteq[n]\) of size \(s\),
condition on the restriction \(X|_{A^c}\). Conditional on each record
of positive probability, let \(P_A(x,z)\) be the conditional
probability of \(X(x)=z\), for \(x\in A\) and \(z\) outside the
recorded image. This is an \(s\times s\) doubly stochastic matrix;
its columns may be labeled by actual output points.
For an independent permutation \(Y\), define \(Q_A\) likewise.
Put
\[
 K_A=\E_{X|_{A^c}} P_AP_A^{\mathsf T},\qquad
 \mathcal D_A(f)=\frac1{2s}\sum_{x,y\in A}K_A(x,y)
 \|f_x-f_y\|_2^2.
\]
The matrix \(K_A\) is symmetric, positive semidefinite and doubly
stochastic, so its eigenvalues lie in \([0,1]\).
For any row-stochastic matrix \(M\) let \(h(M)\) be the average
entropy of its rows. Square roots of row vectors are entrywise.
For \(2\le m\le n\), set \(N=n-m+1\) and, for an integer \(t\ge1\),
\[
 b_t(X)=\log m-\E_{T}h(K_T^t),\qquad
 a_Y=\pos{\log m-H(Y)/N},
\]
where \(T\) is a uniformly chosen \(m\)-subset, independent of \(X,Y\).

\begin{theorem}\label{thm:entropy}
For any independent \(X,Y\) with values in \(S_n\),
\[
 H(YX^{-1})-H(Y)
 \ \ge\
 \frac{Nm}{2nt(2+\log m)}
 \pos{\sqrt{a_Y}-\sqrt{b_t(X)}}^2 .
\]
If \(X\) is supported on \(B_r\) and \(Y\) on \(B_R\), the
distribution on the left is supported on \(B_{R+r}\).
\end{theorem}

\begin{proof}
Write \(Z=YX^{-1}\). Reveal the values of \(Z\) in an independent
uniform random ordering. At a stage with \(s\) unrevealed inputs let
\(I\) be the already revealed ordered tuple of inputs. In addition
to \(I,Z(I)\), condition on \(J=X^{-1}(I)\).
Because \(I\) is uniform and independent of \(X,Y\), the tuple \(J\)
is uniform and independent of \(X,Y\). Given \(J\) and the two
records \(X(J)=I,\ Y(J)=Z(I)\), the conditional distributions of
\(X,Y\) are independent. Let \(A=[n]\setminus J\).
The next input of \(Z\) is uniform outside \(I\); with the additional
conditioning, its distribution of images is a row of \(P_A^{\mathsf
T}Q_A\). Conditioning reduces entropy. Applying the same reveal chain
to \(Y\) therefore gives
\[
 H(Z)-H(Y)\ge \sum_{s=1}^n
 \E_{A,X|_{A^c},Y|_{A^c}}
 \left[h(P_A^{\mathsf T}Q_A)-h(Q_A)\right].
\]
Here \(A\) is uniform of size \(s\).
For fixed records write \(q_x\) for the rows of \(Q_A\), and
\(r_z=\sum_xP_A(x,z)q_x\). The entropy difference equals
\(s^{-1}\sum_{x,z}P_A(x,z)D(q_x\Vert r_z)\).
The elementary inequality \(D(p\Vert q)\ge\|\sqrt p-\sqrt q\|_2^2\)
follows from \(-\log v\ge1-v\), by multiplying its application
to \(v=\sqrt{q_i/p_i}\) by \(2p_i\) and summing.
The weighted mean minimizes squared Euclidean error; applying this
to the square-root rows for each column \(z\) yields
\begin{equation}\label{eq:chain}
 H(Z)-H(Y)\ge\sum_{s=1}^n
 \E_{A,Y|_{A^c}}\mathcal D_A(\sqrt{Q_A}).
\end{equation}

If \(T\subseteq A\) has size \(m\), extend \(f_x\) by zero outside \(A\).
Using two independent samples from the conditional distribution
of \(X\), column by column, gives
\[
 s\mathcal D_A(f)=
 \sum_{z=1}^n \E\,\mathrm{Var}(f_{X^{-1}z}\mid X|_{A^c}).
\]
The law of total variance and the finer record \(X|_{T^c}\) imply
\(s\mathcal D_A(f)\ge m\mathcal D_T(f|_T)\):
when \(z\in X(T^c)\) its preimage is known, so that variance
vanishes. This argument applies with \(f=\sqrt{Q_A}\), conditioning
on the independent record from \(Y\).
Now sample \(s\) uniformly in \(\{m,\ldots,n\}\), then \(A\)
uniform of size \(s\), then \(T\) uniformly inside \(A\).
Let \(Q\) be the restriction of \(Q_A\) to its \(T\)-rows, retaining
all columns. The marginal of \(T\) is uniform of size \(m\), and
\eqref{eq:chain} gives
\begin{equation}\label{eq:two}
 H(Z)-H(Y)\ge \frac{Nm}{n}\E\mathcal D_T(\sqrt Q),
 \qquad \E h(Q)\le H(Y)/N.
\end{equation}
The second assertion follows from the reveal chain for \(Y\),
since averaging over the uniformly sampled rows preserves average
row entropy and all omitted terms are nonnegative.

Write \(u=m^{-1}\sum_{x\in T}q_x\).
The column sums in \(Q\) are at most one, whence \(u_z\le1/m\)
and \(H(u)\ge\log m\). Consequently
\begin{equation}\label{eq:kl}
 \E\frac1m\sum_{x\in T}D(q_x\Vert u)
 =\E[H(u)-h(Q)]\ge a_Y.
\end{equation}

We use the following scalar bound. For \(0\le z\le m\) define
\(F(z)=z\log z-z+1\) by continuity at zero. Then
\[
 z(\log z)^2\le (2+\log m)F(z).
\]
For \(z=e^{-v}\le1\) this follows from \(e^v-1-v\ge v^2/2\);
for \(z=e^v\ge1\), first bound with \(2+v\), and use
\(v-2+(v+2)e^{-v}\ge0\), whose derivative is
\(1-(1+v)e^{-v}\ge0\). Thus \(w\mapsto\sqrt{F(w^2)}\) is
\(\sqrt{2+\log m}\)-Lipschitz on \([0,\sqrt m]\) by differentiation
away from zero and one and continuity at those points.
As a result, whenever probability vectors \(p,q\) have
densities at most \(m\) relative to \(u\), the reverse triangle
inequality in the \(u\)-weighted Euclidean norm gives
\begin{equation}\label{eq:lipschitz}
 \sqrt{D(p\Vert u)}\le \sqrt{D(q\Vert u)}+
 \sqrt{2+\log m}\|\sqrt p-\sqrt q\|_2.
\end{equation}
Coordinates where \(u=0\) are omitted.

Set \(K=K_T\) and \(r_x=(K^tQ)_x\). Both \(q_x,r_x\) are at most
\(mu\) coordinatewise. Applying \eqref{eq:lipschitz} and taking
the \(L^2\) norm over the samples and uniform \(x\), then using
\eqref{eq:kl}, gives
\[
 \sqrt{a_Y}\le\sqrt{b_t(X)}
  +\sqrt{2+\log m}
  \left(\E\,m^{-1}\sum_x\|\sqrt q_x-\sqrt r_x\|_2^2\right)^{1/2}.
\]
Indeed, applying the channel \(Q\) to a row of \(K^t\) and to the
uniform law gives \(r_x,u\); relative entropy does not increase
under a stochastic channel, by the log-sum inequality.
Convexity of squared Hellinger distance in its second argument,
and \(I-K^t\preceq t(I-K)\) by the scalar inequality for eigenvalues
in \([0,1]\), imply
\[
 \frac1m\sum_x\|\sqrt q_x-\sqrt r_x\|_2^2
 \le \frac1m\sum_{x,y}K^t(x,y)\|\sqrt q_x-\sqrt q_y\|_2^2
 \le 2t\mathcal D_T(\sqrt Q).
\]
Combine with \eqref{eq:two} and rearrange. Word support follows
from symmetry of \(S\) and subadditivity of word length.
\end{proof}

\begin{corollary}\label{cor:volume}
Fix \(0<\delta<1/10\) and take \(m=\lfloor n/\log n\rfloor\)
for sufficiently large \(n\).
Suppose a law \(X\) supported on \(B_r\) satisfies
\(b_t(X)\le(\delta/8)\log n\).
There is then a radius \(R=O_\delta(rt(\log n)^2)\) with
\(\log |B_R|\ge(1-\delta)n\log n\).
In particular, if such laws exist with \(r=O(n^2)\) and \(t=n^{o(1)}\)
uniformly over the generating sets, this provides a large word ball
at near-quadratic radius. This is a conditional volume statement,
not an unconditional diameter theorem.
\end{corollary}
\begin{proof}
While \(H(Y)\le(1-\delta)n\log n\),
\(a_Y\ge(\delta/2)\log n\) for sufficiently large \(n\).
Theorem~\ref{thm:entropy} then implies an increment
\(\Omega_\delta(n/(t\log n))\).
Starting at the identity, multiply at each round on the right by
an independent sample from the inverse law of \(X\). Each round adds
at most \(r\) to the radius. At most \(O_\delta(t(\log n)^2)\)
rounds are required, since entropy is bounded above by \(n\log n\).
The entropy of a finitely supported law is at most the logarithm of
the size of its support.
\end{proof}

\section{An unconditional one-point construction}
\begin{theorem}\label{thm:onepoint}
Let \(S=S^{-1}\subseteq S_n\) generate a transitive subgroup. For
\(0<\eta\le1/2\), there exists a law \(X\) supported on
\(B_{C n^2\log(2/\eta)}\) with
\[
 \max_{x,y}|n\Pr(X(x)=y)-1|\le\eta
\]
for an absolute constant \(C\).
\end{theorem}
\begin{proof}
For a current random word \(W\) with one-point matrix \(P\),
write \(p_x\) for its rows, \(u\) for the uniform row and
\(D_x=n\|p_x-u\|_2^2,\ F=\sum_xD_x,\ D=\max_xD_x\).
Initialize with the identity word.
If \(D>1/2\), select a maximizing row. Sort its positive
deviations from \(1/n\) as \(a_1\ge\cdots\ge a_n\ge0\).
Put \(E=n\sum a_i^2\) and \(M=\max_jja_j^3\).
The negative deviations have magnitude at most \(1/n\);
their contribution to \(D\) is at most
\(\sum a_i\le\sqrt E\). Thus \(D\le E+\sqrt E\) and \(E\ge D/4\).
Since \(a_j\le(M/j)^{1/3}\),
\[
 E\le3n^{4/3}M^{2/3},\qquad nM\gg D^{3/2}/n.
\]
Choose \(j\) attaining \(M\), set \(a=a_j>0\) and let \(A\) be
the top \(j\) output coordinates. The maximizing row has mass
at least \(j(1/n+a)\) on \(A\). The number of rows with mass
strictly exceeding \(j(1/n+a/2)\) is less than \(2/a\), because
their total across all rows is \(j\).
The point-action graph is connected. A shortest path to a row
outside this set therefore yields a word \(v\) of length
\(1\le\ell_S(v)\le2/a\) carrying \(x\) to some \(y\)
with \(p_y(A)\le j(1/n+a/2)\).

Independently choose to retain \(W\) or right multiply it by \(v\),
with equal probabilities. The new row matrix is the average of
\(P\) and its row permutation \(P'\). The squared norm identity
and Cauchy--Schwarz give
\[
 F_{\rm old}-F_{\rm new}=\frac n4\|P-P'\|_F^2
 \ge \frac{nja^2}{16}.
\]
Thus the drop per added word length is
\(\gg D^{3/2}/n\gg n^{-1}\max(1/2,F_{\rm old}/n)^{3/2}\).
The process terminates, since each step drops \(F\) by at least
a positive constant times \(1/n\).
Summing by integration over the disjoint intervals of decrease
in \(F\) bounds the maximum word length by
\[
 O\left(n\int_0^{n(n-1)}
 \frac{dz}{\max(1/2,z/n)^{3/2}}\right)=O(n^2).
\]
At termination use two independent copies \(W_1,W_2\), and
put \(V=W_2^{-1}W_1\). Its one-point matrix \(B=PP^{\mathsf T}\)
satisfies \(|B_{xy}-1/n|\le1/(2n)\) by Cauchy--Schwarz on
the deviations of the two rows. Writing \(J\) for the uniform
matrix, \(B^k-J=(B-J)^k\) and every entry has magnitude at most
\(2^{-k}/n\) by induction using matrix multiplication.
Take \(k=\lceil\log_2(1/\eta)\rceil\) independent copies of \(V\).
\end{proof}

Theorem~\ref{thm:onepoint} does not suffice to establish the
hypothesis of Corollary~\ref{cor:volume}. For example, choose
\(X,Y\) independently uniform in the cyclic subgroup generated
by an \(n\)-cycle. Then one-point marginals of \(X\) are exactly
uniform and \(H(YX^{-1})=H(Y)=\log n\).
When \(m<n\), one recorded image determines \(X\), so every
conditional matrix is a permutation matrix, \(K_T=I\), and
\(b_t(X)=\log m\).

\section{A limitation of a weighted local construction}
Consider only the consecutive three-cycles
\((i\ i+1\ i+2)^{\pm1}\) on \([n]\), artificially charging \(n\)
per operation. This models a proof that pays the full linear
word-length estimate for each local move separately.
It is not a lower bound for the original word metric.

\begin{proposition}\label{prop:obstruction}
In this weighted model, at budget \(Cn^2\) the orbit of
\([m]\) among \(m\)-subsets has size at most
\(\exp(O_C(\sqrt n))\).
If \(m=\lfloor n/2\rfloor\), and for a matching every even
subset of its edges can be swapped within the same budget,
the matching has at most \(1+\sqrt{2Cn}\) edges crossing the
middle cut.
\end{proposition}
\begin{proof}
For \(U=\{a_1<\cdots<a_m\}\), put \(E(U)=\sum_i(a_i-i)\).
Each consecutive three-cycle changes \(E\) by at most two:
on the three positions consider the single occupied or single
unoccupied position, if there is one. The budget permits at most
\(Cn\) moves, so \(E(U)\le 2Cn\).
The list \(a_i-i\) is nonnegative and nondecreasing, hence injects
the possible sets into partitions of integers up to \(N=\lfloor2Cn\rfloor\).
For \(s>0\) the number is at most
\[
 e^{sN}\prod_{j\ge1}(1-e^{-sj})^{-1},\quad
 \log\prod_{j\ge1}(1-e^{-sj})^{-1}
 =\sum_{k\ge1}\frac1{k(e^{sk}-1)}
 \le \frac1s\sum_{k\ge1}k^{-2}.
\]
Choose \(s=N^{-1/2}\) when \(N\ge1\); the case \(N=0\) is trivial.
If a matching has \(k\) crossing edges, select its largest even
number \(p\le k\) of crossing edges. The \(p\) left endpoints
are distinct, as are the \(p\) right endpoints. Their total
right-minus-left displacement is at least \(p^2\):
it is minimized by the \(p\) endpoints closest to the cut on
each side. Swapping them therefore raises \(E\) by at least
\(p^2\), so \(p^2\le2Cn\), proving the bound on \(k\).
\end{proof}
This isolates a limitation of one particular accounting method:
a proof of near-quadratic diameter must use additional structure
of the original generators to amortize the cost of local words
or construct other short words.

\section{From large word balls to alternating subgroups}
We provide the volume-to-diameter step from the preceding research
note 071, to make the conditional exponent explicit. For a set
\(Z\subseteq[n]\), write \(\operatorname{Alt}(Z)\) for the group
of even permutations of \(Z\), fixing its complement pointwise.

\begin{lemma}[Projection of a high-entropy permutation family]\label{lem:projection}
Let \(\mathcal A\subseteq S_d\) be nonempty, put
\(H_*=1+\log d-d^{-1}\log|\mathcal A|\), and set
\(D=\mathcal A^{-1}\mathcal A\). If \(d e^{-H_*}/H_*^7\) is
sufficiently large, there is \(Z\subseteq[d]\) with
\[
 |Z|\gg d e^{-H_*}/H_*^7
\]
such that every permutation of \(Z\) is the restriction to \(Z\)
of an element of \(D^{O(H_*^2)}\) preserving \(Z\) setwise.
All constants are absolute.
\end{lemma}
\begin{proof}
Write \(H=H_*\) within this proof, and let \(\pi\) be uniform in
\(\mathcal A\). Use an independent uniformly random reveal order.
If \(h_j\) is the average conditional entropy of the next image
after \(j\) images are known, then \(h_j\) is nonincreasing and
\(\sum_{j=0}^{d-1}(\log d-h_j)\le dH\).
Choose
\[
\begin{gathered}
 \kappa=(4H)^{-1},\quad a=\kappa/8,\quad
 \lambda=10^{-3},\quad \xi=\kappa\lambda/16,\\
 r=\lceil2H/\xi\rceil,\quad J=\lceil16Hr/(\kappa\xi)\rceil,\quad
 q=\lfloor ad/J\rfloor .
\end{gathered}
\]
The size hypothesis ensures \(q\ge1\).
For \(j\le \lfloor ad\rfloor\),
\(h_j\ge\log d-H/(1-a)\). By telescoping, there exists
\(j\in\{0,q,\ldots,(J-1)q\}\) with \(h_j-h_{j+q}\le2H/J\).
Condition on an actual ordered input prefix and its images;
there are \(s=d-j\) remaining points and outputs. Let \(W\)
be the conditional one-point matrix. For a uniform ordered
\(q\)-tuple \(I\) of remaining inputs, write
\[
 \operatorname{TC}(L)=\sum_{i=1}^{q}H(L_i)-H(L)
\]
for total correlation. A prefix record can be chosen with
\begin{equation}\label{eq:prefix}
 \log d-h(W)\le(1+\kappa)H,\qquad
 \E_I \operatorname{TC}(\pi(I))\le \xi q/(2r).
\end{equation}
In fact the expected left quantity is at most \(H/(1-a)\),
so the first bound holds on a fraction at least
\(1-[(1-a)(1+\kappa)]^{-1}\ge\kappa/2\) of records.
The expected total correlation is
\(\sum_{i=0}^{q-1}(h_j-h_{j+i})\le2Hq/J\);
the failure probability for the second bound is
at most \(4rH/(J\xi)\le\kappa/4\), proving simultaneous existence.

Two independent conditional samples taken as a quotient have
one-point matrix \(P=WW^{\mathsf T}\) (row convention).
The quotient belongs to \(D\) and fixes the prefix pointwise.
The mean row entropy of \(P^l\) is nondecreasing in \(l\) and
\(h(P)\ge h(W)\). Choose \(1\le l\le r\) with
\(h(P^{l+1})-h(P^l)\le\xi\). Write \(Q=P^l,\ R=PQ\).
The mixture identity gives
\begin{equation}\label{eq:mixidentity}
 \frac1s\sum_{i,j}P_{ij}D(Q_j\Vert R_i)
 =h(R)-h(Q)\le\xi.
\end{equation}
Here and below \(Q_j,R_i\) denote rows. Let \(U\) be a product
of \(l\) independent conditional quotients. Its law is on \(D^l\)
and has one-point matrix \(Q\). Further,
\begin{equation}\label{eq:tc}
 \E_I\operatorname{TC}(U(I))\le\xi q.
\end{equation}
To justify this, for independent random permutations \(g,h\)
and fixed \(I\), compare their action on the ordered tuple to
the law obtained by independent propagation of each coordinate
through the corresponding one-point channels. The relative entropy
chain rule, followed by dropping the intermediate tuple, gives
\[
 \operatorname{TC}(hg(I))
 \le\operatorname{TC}(g(I))+
   \E_{L=g(I)}\operatorname{TC}(h(L)).
\]
Averaging over uniform \(I\) makes \(L\) uniform among ordered
distinct tuples. For an inverse law, the averaged total correlation
is unchanged: both the one-point and tuple matrices are doubly
stochastic and become transposes under inversion, whose total
entrywise row entropies are unchanged. Applying \eqref{eq:prefix}
to each of the \(2l\) factors proves \eqref{eq:tc}.

Set \(M=s e^{-(1+2\kappa)H-1}\) and \(w_{ij}=\min(1,MP_{ij})\).
Row and column sums of \(w\) are at most \(M\). Also
\begin{equation}\label{eq:w}
 \sum_{i,j}w_{ij}\ge(\kappa/2)Ms .
\end{equation}
Indeed the probability mass (with uniform row index) having
\(P_{ij}>1/M\) is at most
\(((1+\kappa)H+1/e)/((1+2\kappa)H+1)\le1-\kappa/2\):
the mean relative entropy of the rows of \(P\) to uniform is
at most \((1+\kappa)H\), and the total magnitude of negative
terms in it is at most \(1/e\). On the remaining positions
\(w_{ij}=MP_{ij}\).

Sample \(I\) uniformly. For each \(i\) retain each member \(j\)
of \(I\) with probability \(w_{ij}\) to form an ordered subtuple \(I_i\).
These choices are independent of \(U\).
By \eqref{eq:w} the expected total length is at least \(\kappa Mq/2\).
A position's conditional entropy contribution to total correlation
in any subtuple is no greater than its contribution in the full
tuple, and its expected multiplicity across the subtuples
is at most \(M\). By \eqref{eq:tc}, the expected total correlation
over all subtuples is at most \(M\xi q\).
Also \eqref{eq:mixidentity} and \(w_{ij}\le MP_{ij}\) give
\[
 \E \sum_i\sum_{j\in I_i}D(Q_j\Vert R_i)\le M\xi q.
\]
Adding, using the relative entropy identity for a joint law versus
a product reference law, gives
\[
 \E\sum_i
 D\big(\mathcal L(U(I_i)\mid I,(I_j)_j)\ \Vert\
                    R_i^{\otimes |I_i|}\big)\le2M\xi q.
\]
Discard subtuples of length less than \(\kappa Mq/(4s)\);
the expected retained total length is at least \(\kappa Mq/4\).
Some realization and subtuple \(L=I_i\) therefore satisfy
\[
 v=|L|\ge\frac{\kappa q}{4}e^{-(1+2\kappa)H-1},\qquad
 D(\mathcal L(U(L))\Vert R_i^{\otimes v})\le (8\xi/\kappa)v
 \le\lambda v .
\]
There is no conditioning on the values of \(U(L)\) in this
selection. Now partition those values by their unordered image
set. Because they are distinct, the product reference law,
conditional on a given such image set of positive probability,
is uniform on its \(v!\) orderings. The relative entropy chain
rule gives one image set for which the conditional entropy of
orderings is at least \(\log(v!)-\lambda v\).
There are at least \(v!e^{-\lambda v}\) attained orderings.
Divide all corresponding elements of \(D^l\) on the left by
one representative; since \(D\) is symmetric, these lie in
\(D^{2l}\), preserve \(L\), and induce that many permutations of it.

Restrict these permutations to \(p=\lfloor v/16\rfloor\) fixed input
positions. The resulting family \(F\subseteq[v]^p\) has
\[
 |F|/v^p\ge(15/16)^p e^{-v/1000}.
\]
Let \(b=\lfloor v/2\rfloor\). By the multivalued Sauer inequality of
Hanneke, Meng, Moran and Shaeiri \cite[Theorem~2.1]{Sauer},
if its largest \(b\)-DS-shattered set of coordinates has size \(z\),
\[
 |F|\le\sum_{u=0}^z {p\choose u}(v-b)^u b^{p-u}.
\]
If \(z<p/16\), multiplying summands by \(4^{p/16-u}\)
and summing over all \(u\) bounds \(|F|/v^p\) above by
\(4^{p/16}(5/8)^p\), contradicting the preceding lower bound
for large \(v\).
Hence some \(Z\) of size at least \(p/16\) has a nonempty
projected subfamily in which every coordinate line through a
member contains at least \(b+1>v/2\) values. For any prescribed
permutation \(\sigma\) on \(Z\), choose two members of this
subfamily, and successively adjust coordinate \(x\) of the first
and coordinate \(\sigma(x)\) of the second so that their designated
values agree. The sets of possible values intersect since each
has size greater than \(v/2\) in an alphabet of size \(v\).
Each adjustment preserves all other coordinates in its member,
so the previously arranged agreements remain. Lifting the two
members gives \(g,h\in D^{2l}\) with
\(g(x)=h(\sigma(x))\) for \(x\in Z\); thus \(h^{-1}g\in D^{4l}\)
preserves \(Z\) and acts as \(\sigma\).
Finally \(r=O(H^2),J=O(H^5),q\gg d/H^6\), and
\(v\gg de^{-H}/H^7\); this proves the claim.
\end{proof}

\begin{theorem}[Alternating subgroup extraction]\label{thm:extract}
Fix \(0<\eta<1/2\). Suppose \(\mathcal A\subseteq S_n\) and
\(|\mathcal A|\ge n^{(1/2+\eta)n}\).
Write \(K=\log n-n^{-1}\log|\mathcal A|\) and
\(D=\mathcal A^{-1}\mathcal A\). For sufficiently large \(n\)
there is \(Z\subseteq[n]\) such that
\[
 |Z|\gg ne^{-K}/(1+K)^{10},\qquad
 \operatorname{Alt}(Z)\subseteq D^{O_\eta((1+K)^2)}.
\]
\end{theorem}
\begin{proof}
Let \(\pi\) be uniform in \(\mathcal A\) and for \(i\notin J\) put
\(d_i(J)=\log n-H(\pi(i)\mid\pi|_J)\).
Using a uniform reveal order and the chain rule, the mean
conditional deficiencies \(u_j\) satisfy \(\sum_{j=0}^{n-1}u_j=nK\).
Choose a uniform contiguous window \(C\) of
\(k=\lfloor n/(4(1+K))\rfloor\) points in that order.
Denote the preceding and following point sets by \(V,Y\), and for
\(i\in C\) define
\(L_i=d_i(V\cup(C\setminus\{i\}))\),
\(R_i=d_i(Y\cup(C\setminus\{i\}))\).
For uniform \(i\in C\) the mean sum is
\[
 \E(L_i+R_i)=\frac{2}{n-k+1}\sum_{j=k-1}^{n-1}u_j
 \le2K+1.
\]
By Markov, a fraction at least \(1/(2K+2)\) of the sampled
positions have sum at most \(2K+2\).
Fix a window attaining this fraction, interchange its two sides
if needed, and retain at least half those positions with \(L_i\le R_i\).
Group these by \(a=\lfloor L_i\rfloor\). Some group \(W\), of size
\(w\gg n/(1+K)^3\), satisfies
\[
 0\le a\le K+1,\qquad L_i<a+1,\quad R_i\le2K+2-a\quad(i\in W).
\]
The reveal-chain entropy of \(\pi|_W\) given \(\pi|_V\) is at least
\(w(\log n-a-1)\) by monotonicity of conditional entropy.
Revealing its unordered image costs at most
\(\log{n\choose w}\le w\log(en/w)\).
Some record thus yields a family \(\mathcal A_0\) of bijections on
\(W\) to a fixed image set with
\(\log|\mathcal A_0|\ge w(\log w-a-2)\).
Choose one extension in \(\mathcal A\) per bijection.
All quotients of these extensions fix \(V\) pointwise and preserve \(W\).
After identifying the image set with \(W\), apply
Lemma~\ref{lem:projection} to these bijections, with
\(H_*\le a+3\). Its size requirement holds as
\(K\le(1/2-\eta)\log n\).
Obtain \(Z\subset W\) of size
\[
 t\gg we^{-a}/(1+K)^7\gg ne^{-a}/(1+K)^{10}.
\]
Every permutation of \(Z\) has a lift in \(D^{O((1+K)^2)}\)
fixing \(V\) and preserving \(Z\); its extra action is only on
\((C\setminus Z)\cup Y\).

For the other side, condition anew on the record of
\(Y\cup(C\setminus Z)\) and then the unordered image of \(Z\).
By the bounds on \(R_i\), sequential conditioning and the same
image-set counting bound, there is a record with at least \(M_Z\)
attained orderings of \(Z\), where
\[
 \log M_Z\ge t(\log t-2K-3+a)
   \ge t(\log n-2K-10\log(1+K)-O(1))
   \ge \eta t\log n
\]
for sufficiently large \(n\).
Quotients by one representative give elements of \(D\)
preserving \(Z\) and fixing \(Y\cup(C\setminus Z)\), whose extra
action is only on \(V\). Since the number of permutations of
\(t\) points moving fewer than \(\eta t/2\) is at most
\((t+1)t^{\eta t/2}<M_Z\), one such quotient \(\alpha\)
moves at least \(\eta t/2\) points of \(Z\).
In each nontrivial cycle of \(\alpha|_Z\) choose an independent
set in cyclic order of size at least one third of the cycle
length, giving \(I\subset Z\) with \(|I|\ge\eta t/6\) and
\(I\cap\alpha I=\emptyset\).

For \(j\le\lfloor\eta t/12\rfloor\) let \(\tau\) be a product of
\(j\) disjoint transpositions on \(I\) and \(g\) its left lift.
With commutator convention \([g,\alpha]=g\alpha g^{-1}\alpha^{-1}\),
the two extra actions outside \(Z\) commute and disappear.
On \(Z\) the commutator is
\(\tau\,(\alpha|_Z\,\tau^{-1}(\alpha|_Z)^{-1})\), a product of
\(2j\) disjoint transpositions. Its conjugates by arbitrary left
lifts give every such product, at cost \(D^{O((1+K)^2)}\).
For \(j\) disjoint three-cycles \((a_i b_i c_i)\), take a spare
matching \(u\) of \(j\) transpositions outside their \(3j\)
points (possible since \(5j\le t\)). Then
\[
 \prod_i(a_i b_i c_i)=
 \left(u\prod_i(a_i b_i)\right)
 \left(u\prod_i(b_i c_i)\right).
\]
Both factors are among the obtained products of \(2j\)
transpositions. Thus any layer of disjoint three-cycles costs
only \(D^{O_\eta((1+K)^2)}\), by splitting into a bounded
number of batches.

Every permutation is a product of two involutions, by expressing
each cycle as two reflections of its cyclic index set.
For an even permutation the involutions have the same parity.
An even involution is a product of two layers of disjoint
three-cycles, using
\((a b)(c d)=(a c b)(a c d)\) on paired transpositions.
If both involutions are odd, take one transposition from each
and place them adjacently at the center of the product.
Their product is the identity, a three-cycle, or a product of
two disjoint transpositions, hence costs at most two additional
layers. In all at most six layers suffice. Combining the
costs and \(a\le K+1\) proves the assertion.
\end{proof}

\section{From alternating subgroups to the group diameter}
\begin{lemma}\label{lem:cover}
Let \(G=A_n\) or \(S_n\), \(S=S^{-1}\) generate \(G\), and
suppose \(\operatorname{Alt}(Z)\subseteq B_L\), \(|Z|=t\)
and \(t^2/n\ge100\). Put \(q=n/t\). Then, for sufficiently
large \(n\),
\[
 \operatorname{diam}(G,S)\ll
 (L+qn^2)(q^4+q^3\log n)+1.
\]
\end{lemma}
\begin{proof}
Let \(d=\lceil3q\rceil\), and let \(T\) consist of the words
\(v\in B_{2d}\) with \(|Z\cap vZ|\ge t^2/(2n)\).
It is symmetric. Let \(H=\langle T\rangle\).
If \([G:H]\ge d\), take \(d\) representatives \(g_i\) of distinct
left cosets \(g_iH\) of word length less than \(d\), by exploring
the connected coset graph. Then
\(|g_i Z\cap g_j Z|<t^2/(2n)\) for \(i\ne j\), since otherwise
\(g_i^{-1}g_j\in T\subset H\).
By Cauchy--Schwarz for the coverage counts of these \(d\)
sets, \(d^2t^2/n\le dt+d(d-1)t^2/(2n)\), giving
\(d+1\le2q\), a contradiction. Thus \([G:H]<d<n\).
An intransitive subgroup of \(A_n\) or \(S_n\) has index at
least \(n\), being contained in a setwise stabilizer of a
nonempty proper subset, so \(H\) is transitive.

By Theorem~\ref{thm:onepoint} applied to \(T\), a law on
\(O(n^2)\) letters of \(T\) has one-point entries at least
\(1/(2n)\). Every sampled word has original length \(O(qn^2)\).
Every point therefore lies in a random translate \(wZ\) with
probability at least \(1/(2q)\).
Consecutive prefixes of a word in \(T\) give translates meeting in
at least \(t^2/(2n)\). Set \(b=\lfloor t^2/(16n)\rfloor\ge6\).

Start with \(U_0=Z\). If the current union \(U\) has complement
of size \(h\ge t/2\), some translate \(wZ\) has at least
\(h/(2q)\ge4b\) points outside it. Along the prefixes of \(w\),
take the first translate having at least \(b\) points outside
\(U\). It intersects the previous translate in at least \(8b\)
points, of which fewer than \(b\) were outside \(U\);
hence it also overlaps \(U\) in at least \(b\) points.
Adjoin it. In at most \(O(n/b)=O(q^2)\) iterations \(h<t/2\).
After that, averaging gives a translate reducing the complement
by a factor at most \(1-1/(2q)\), and every chosen translate
overlaps the current union by more than \(t/2\ge b\).
After another \(O(q\log n)\) iterations we have the full set.
In sum, \(U_i=U_{i-1}\cup Z_i\) with
\(|Z_i\cap U_{i-1}|\ge b\), \(U_k=[n]\), and
\(k=O(q^2+q\log n)\). Every
\(\operatorname{Alt}(Z_i)\) is contained in
\(B_{L+O(qn^2)}\) by conjugation.

For any set \(I\) of at most \(b\) points, traverse \(i=k,\ldots,1\)
in reverse, moving the points of its current image lying in \(Z_i\)
into \(Z_i\cap U_{i-1}\) by an even permutation on \(Z_i\).
There are enough target points; the specified injection extends
to an even permutation, since at least two points' images remain
unspecified (\(t-b\ge2\)).
Points outside \(Z_i\) are left fixed. The resulting image of
\(I\) lies in \(Z\), at total cost at most \(k(L+O(qn^2))\).
Thus an even permutation supported on at most \(b\) points is
realized by transporting the support into \(Z\), realizing the
permutation there, and transporting it back.
Every even permutation is a product of at most \(n\) three-cycles
by pairing transpositions in a cycle decomposition. Divide this
product into batches of \(\lfloor b/3\rfloor\) three-cycles, so
each batch is supported on at most \(b\) points.
The number of batches is \(O(n/b)=O(q^2)\).
For \(S_n\) append an odd generator when necessary. Multiplying the
bounds proves the lemma.
\end{proof}

\section{Quantitative conditional diameter theorem}
\begin{theorem}\label{thm:tradeoff}
Let \(G=A_n\) or \(S_n\) and \(S=S^{-1}\) generate \(G\).
Fix \(0\le\beta<1/2\) and \(\rho,\tau\ge0\); take
\(m=\lfloor n/\log n\rfloor\).
Suppose, uniformly along the family of generating sets under
consideration, there exist a short-law \(X\) and a positive integer \(t\)
with
\[
 X\in B_{n^{2+\rho+o(1)}}\ \text{almost surely},\qquad
 t\le n^{\tau+o(1)},\qquad
 b_t(X)\le(\beta+o(1))\log n.
\]
Then
\begin{equation}\label{eq:tradeoff}
 \operatorname{diam}(G,S)
 \le n^{\max\{\,2+\rho+\tau+4\beta,\;2+5\beta\,\}+o(1)}.
\end{equation}
In particular the choices \(\rho=\tau=\beta=0\) give
\(n^{2+o(1)}\); and \(5\beta\le1\),
\(\rho+\tau+4\beta\le1\) give \(n^{3+o(1)}\).
\end{theorem}
\begin{proof}
Fix \(\delta\in(\beta,1/2)\). While \(H(Y)\le(1-\delta)n\log n\),
the quantity \(a_Y\ge(\delta-o(1))\log n\). Thus for all sufficiently
large \(n\) the difference of square roots in Theorem~\ref{thm:entropy}
is at least a positive constant depending on \(\delta,\beta\)
times \(\sqrt{\log n}\). Each step adds entropy
\(\gg_{\delta,\beta} n/(t\log n)\), at radius cost just
\(n^{2+\rho+o(1)}\). After \(O_{\delta,\beta}(t\log^2 n)\) steps,
there is a ball \(B_R\) with
\[
 R\le n^{2+\rho+\tau+o(1)},\qquad
 |B_R|\ge n^{(1-\delta)n}.
\]
Apply Theorem~\ref{thm:extract} to the set \(\mathcal A=B_R\).
Here \(K\le\delta\log n\), and we may take
\(\eta=1/2-\delta>0\). We obtain
\(\operatorname{Alt}(Z)\subseteq B_L\) where
\(L=O_\delta((1+K)^2R)\), \(|Z|\ge n^{1-\delta-o(1)}\).
In particular \(|Z|^2/n\to\infty\); write \(q=n/|Z|\).
Lemma~\ref{lem:cover} gives
\[
 \operatorname{diam}(G,S)
 \ll (L+qn^2)(q^4+q^3\log n)+1
 \le n^{\max\{\,2+\rho+\tau+4\delta,\;2+5\delta\,\}+o(1)}.
\]
Since \(\delta>\beta\) is arbitrary, this proves \eqref{eq:tradeoff},
in the sense that every fixed positive slack in the exponent holds
uniformly for sufficiently large \(n\).
\end{proof}

\begin{corollary}[A spectral form of the missing estimate]\label{cor:spectral}
For each \(m\)-set \(T\), let \(\Pi_T\) denote the projection onto the
eigenspaces of \(I-K_T\) with eigenvalues in \([0,\lambda)\).
For \(0<\lambda<1\) and \(t=\lceil\log(m)/\lambda\rceil\),
\[
 b_t(X)\le \log\!\big(2\,\E_T\operatorname{rank}\Pi_T\big).
\]
Consequently a sufficient condition for near-quadratic diameter,
uniformly in arbitrary generating sets, is the existence of a law
\(X\) on \(B_{n^{2+o(1)}}\) and a threshold
\(\lambda=n^{-o(1)}\) with
\[
 \E_T\#\{\text{eigenvalues of }I-K_T\text{ smaller than }\lambda\}
 =n^{o(1)}.
\]
More generally a threshold \(n^{-\tau+o(1)}\) and expected rank
at most \(n^{\beta+o(1)}\) supply the parameters of
Theorem~\ref{thm:tradeoff}.
\end{corollary}
\begin{proof}
The constant eigenvector belongs to the projected space and hence
\(\Pi_T(x,x)\ge1/m\). Spectral calculus yields
\(K_T^{2t}\preceq\Pi_T+m^{-2}I\).
Row entropy is at least the negative logarithm of squared row
\(\ell^2\) norm, so
\[
 b_t(X)\le\E_T\frac1m\sum_{x\in T}
    \log(mK_T^{2t}(x,x))
 \le\E_T\frac1m\sum_x\log(2m\Pi_T(x,x))
 \le\log(2\E_T\operatorname{rank}\Pi_T)
\]
by concavity of the logarithm.
\end{proof}

\begin{remark}[Exact asymptotic reduction]
Allowing the short-law radius \(n^{2+o(1)}\), the two zero-loss
conditions \(t=n^{o(1)}\) and \(b_t(X)=o(\log n)\) are also
necessary for a uniform \(n^{2+o(1)}\) diameter theorem: if the
diameter already satisfies that bound, take \(X\) uniform on \(G\)
and \(t=1\). For \(m\ge3\) every conditional one-point matrix
on the remaining \(m\) points is uniform, since the remaining
permutations are all permutations or one parity class, and
\(K_T\) is the uniform matrix. Thus \(b_1(X)=0\).
This is an equivalence of asymptotic goals, not an unconditional
proof of the existence of the required short law.
\end{remark}

\section{Open input and scope}
The conditional-matrix estimate in Theorem~\ref{thm:entropy}
reduces a large-volume goal to finding a single short law whose
conditional matrices have small entropy deficiency. One-point
mixing alone is insufficient, and Proposition~\ref{prop:obstruction}
does not negate the possibility of constructing better short laws
from the original generators. We leave the general construction
open. No new unconditional exponent for \(A_n\) or \(S_n\)
is asserted here.

\paragraph{Use of AI.}
The argument was developed in AI-assisted research notes, including
the 29 December 2026 notes 071 and 072, and the English exposition and
audit were prepared with ChatGPT. GPT-6.2 Sol supplied the weighted
local obstruction in a first API exploration. The subsequent
Astra request did not return a mathematical result; no claim is
based on it. The manuscript does not claim independent peer review or complete formalization.

\paragraph{Partial formal verification.}
Two ancillary Lean 4.19.0 files, with Mathlib v4.19.0 for the real
scalar lemmas, were successfully checked: seven integer arithmetic
lemmas (local moment change, cumulative bound, and sorted crossing
endpoint displacement) and five finite scalar lemmas (weighted
center decomposition, conditional variance decrease, two-copy
variance identity, the scalar power inequality and its weighted
form). All twelve compiled without \texttt{sorry}; the reported
axioms are subsets of the usual \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The permutation reveal chain, entropy inequalities, matrix
spectral theorem, partition asymptotics and general diameter
problem have not been formally verified.

\end{document}